\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Average shadowing without asymptotic average shadowing},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\card}[1]{\lvert#1\rvert}

\newcommand{\cD}{\mathcal D}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Xx}{X^{\pm}}

\newcommand{\Ww}{\overline d_{\rm W}}
\newcommand{\Bb}{\overline d_{\rm B}}

\begin{document}
\begin{center}
{\LARGE\bfseries Average shadowing without\\[3pt]
asymptotic average shadowing\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
If a sequence of orbit segments can be traced with arbitrarily
small average error, can one orbit trace it with average error
tending to zero? We give a negative answer even for a mixing
hereditary binary subshift with dense periodic points and
partial specification. The example answers questions of
Kulczycki, Kwietniak and Oprocha and of Can and Kulczycki.
The missing limit is generic for a two-point orbit.

The number of free sites needed to join arbitrary words
with at most a fraction $\eta$ of errors in each word
is of order $1/\eta$. Any smaller order guarantees
asymptotic average shadowing. The construction uses
alternating parity requirements on dyadic intervals.
Bounding the number of possible starting positions
lets us control the error in each prescribed word.

There is also an arithmetic distinction. Shifting the
M\"obius function by one on alternate dyadic intervals
preserves every limiting word frequency. For one fixed
ternary subshift the interval of attainable limiting
correlations changes from $[-6/\pi^2,6/\pi^2]$ to its
interior. All self-joinings of the original law can be
realized over the original sequence. Over the shifted
sequence the realizable self-joinings are dense in total
variation and none is ergodic. Both endpoints and every
self-joining return for logarithmic averages on all
windows of diverging ratio.

We give a tracing theorem for these windows and characterize
the stationary laws on a full shift for which every generic
point lifts to every prescribed joining with another full
shift. The condition is expressed in terms of the support
of the ergodic decomposition.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.27em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{One orbit for all accuracies}\label{sec:question}

Alternate zeros and ones, changing phase at the powers
of two. Place the ones at the odd positions of $[1,2)$,
the even positions of $[2,4)$, the odd positions of
$[4,8)$, and so on. The first fifteen letters, with
bars at the cuts, are
\[
                       1\mid 10\mid 0101\mid 10101010 .
\]
Every fixed word has the same limiting frequency as on
the alternating orbit. The number of changes of phase before $N$ is only
$O(\log N)$.

A system containing the two phases can follow each interval
separately. Suppose it can also join arbitrarily many
orbit segments at any fixed positive tolerance. Can it
follow the entire sequence with a vanishing proportion of
errors? The example below can do the former even with
periodic orbits. Every individual orbit makes a positive
upper proportion of errors, which can depend on the orbit.

\subsect{Shadowing}
For a compact metric system $(Z,T,d)$ and a sequence
$(z_n)_{n\ge1}$, call $d(Tz_n,z_{n+1})$ the step error
and $d(T^nz,z_n)$ the tracing error of $z$. Our systems
are invertible, so starting at $1$ instead of $0$ has
no effect. We use the conventions of
\cite[Definitions~2.7--2.10 and 2.15--2.17]{CK}.

\begin{itemize}
\item \emph{Average shadowing} asks, for every $\eps>0$,
for a $\delta>0$ such that whenever the step errors average
less than $\delta$ on all sufficiently long intervals, some
point has upper prefix average tracing error less than $\eps$.
The threshold length may depend on the sequence.
\item \emph{Asymptotic average shadowing} asks that whenever
the step errors have prefix average tending to zero, some
point have tracing errors with prefix average tending to zero.
\item \emph{Partial shadowing} asks, for every $\eps>0$,
for a $\delta>0$ such that in every finite sequence with
a fraction greater than $1-\delta$ of its steps of error
less than $\delta$, some point traces a fraction greater
than $1-\eps$ of its sites with error less than $\eps$.
\end{itemize}

For two points of $Z$ the upper prefix average of their
orbit distances defines the Besicovitch pseudometric.
Completeness means completeness after identifying points
at distance zero.

A subshift is a nonempty closed shift-invariant subset
of a full shift on a finite alphabet with indices in $\Z$.
The shift $\sigma$ moves the symbol at $n+1$ to $n$.
A word is admissible if it occurs in the subshift.
For a subshift $Z$ and $0<\eta<1$, let $G_Z(\eta)$ be
the smallest positive integer $G$ with the following property.
Prescribe admissible words on finitely many disjoint integer
intervals, leaving at least $G$ free sites between successive
intervals. There must be a single point of $Z$ whose
number of discrepancies on \emph{each} prescribed word
of length $m$ is at most $\eta m$.
Use $+\infty$ if there is no such $G$.

\begin{thm}\label{th:sharp}
If $G_Z(\eta)=o(1/\eta)$ as $\eta\downarrow0$, then $Z$
has asymptotic average shadowing.

There exists a mixing hereditary binary subshift $X$ with
dense periodic points, partial specification, partial
shadowing and average shadowing, such that
\[
                G_X(\eta)\asymp 1/\eta.
\]
It is Besicovitch incomplete and fails asymptotic average
shadowing. A missing limit is generic for the uniform measure
on the alternating orbit. The upper bound holds also for
periodic prescriptions with their prescribed period.
The lower bound already holds for two words.
\end{thm}

Hereditary means that any set of ones can be changed to
zeros. Partial specification is Yaari's property with
periods \cite[Definitions~4.1--4.2]{Yaari}. We give its
precise metric form in Section~\ref{sec:spacing}.
The rate above counts changes of symbols. It measures
a common gap as a function of the tolerated error
fraction in each word, regardless of length. For gaps
or numbers of mistakes indexed by length see
\cite[Definitions~2.16--2.18]{Pavlov}. For gaps depending
on the preceding length and a metric accuracy with
tracing at every date see \cite[Definition~1.1]{LTY}.
Changing the window of coordinates required for metric
accuracy can change a rate.

The theorem answers the second part of Question~10.3
of Kulczycki, Kwietniak and Oprocha \cite{KKO} in the
negative, and Question~3.15 of Can and Kulczycki \cite{CK}
in the affirmative. In \cite[Example~9.1 and Theorem~9.2]{KKO} the separation
was obtained on a noncompact space. For surjective compact
systems, Can and Trilles \cite[Theorems~4.4 and 4.6, Question~7.4]{CT}
identified the missing condition as Besicovitch completeness
and related asymptotic average shadowing to Kamae's vague
specification \cite{Kamae}. The converse from average
to asymptotic average shadowing also appears as open in
\cite[diagram (1.1)]{WWZ}. In the forward direction
the latter property implies the former without a
surjectivity hypothesis \cite[Theorem~4.2]{WOC}.

The other question in \cite[Question~10.3]{KKO} concerns
almost specification. The example of Kwietniak, Oprocha
and Rams \cite[Section~6]{KOR} with weak specification
but without almost specification has asymptotic average
shadowing by \cite[Theorem~18]{KLO}. Our example fails
both weak and almost specification by
\cite[Theorem~18]{KLO} and \cite[Theorem~3.5]{KKO}.
The implications from partial
specification to partial and average shadowing are known
\cite[Lemma~4.7]{Yaari}, \cite[Theorem~3.9]{CK}.
We include the short argument for the word condition
we use.

\subsect{Changing the weight while keeping its law}
Let $\mu$ be the M\"obius function. For $n\ge1$ put
\begin{align*}
 r(n)&=k\bmod 2\qquad (2^k\le n<2^{k+1}),&
 a_n&=\mu(n+r(n)),\\
 M(n)&=\mu^2(n)\mu^2(n+2),&
 u_n&=M(n+r(n)).
\end{align*}
We use the constants
\[
      \rho=\prod_q(1-q^{-2})=\frac6{\pi^2},\qquad
      p=\prod_q(1-2q^{-2}),
\]
where $q$ runs through the primes. The binary sequence $M$
has all its ones in odd positions, since for even $n$ one of
$n,n+2$ is divisible by four. This is how the alternating
phases enter the arithmetic problem.

For a real sequence $f=(f_n)$ write
\[
 P_N f=\frac1N\sum_{n=1}^N f_n,\qquad
 L_{U,V}f=\frac{\sum_{U\le n<V} f_n/n}
                 {\sum_{U\le n<V}1/n}\quad(1\le U<V),
\]
with a nonempty sum. A uniform logarithmic limit means
convergence as $V/U\to\infty$, uniformly in the location
of the window. In particular the left endpoint need not
tend to infinity. A point is generic in either sense
if the corresponding averages of every continuous function
along its orbit converge to the integral under the given
law. A positive-index sequence in a full shift can be
completed arbitrarily at the remaining sites.

\begin{thm}\label{th:mu}
The subshift $X$ of Theorem~\ref{th:sharp} can be chosen
so that the ternary subshift
\[
  \Xx=\{x\in\{-1,0,1\}^{\Z}:(|x_nx_{n+2}|)_{n\in\Z}\in X\}
\]
has the same properties, with heredity interpreted as
erasing symbols. The following are the sets of limits
of $P_N(vx)$ and of $L_{U,V}(vx)$ as the single point
$x$ varies over the indicated system.
\[
\begin{array}{ccll}
\text{weight }v &\text{system}&\text{prefix}&
                              \text{uniform logarithmic}\\ \hline
\mu&\Xx&[-\rho,\rho]&[-\rho,\rho]\\
a&\Xx&(-\rho,\rho)&[-\rho,\rho]\\
M&X&[0,p]&[0,p]\\
u&X&[0,p)&[0,p]
\end{array}
\]
Every missing endpoint is attained on all logarithmic
windows by a point attaining it also along a subsequence
of prefixes. The two signed weights are generic for the
same ergodic law supported on $\Xx$, and the two binary
weights for the same ergodic law supported on $X$.
\end{thm}

Only the assertion about the full signed law uses the
ordinary Chowla theorem of Vojdanovski with Codex \cite{V}.
The interval calculation uses elementary estimates for
squarefree integers. It shows that the existence of an
orbit attaining a limiting correlation can depend on more
than all the finite word frequencies of a weight.

\subsect{Generic points and their lifts}
If the empirical laws of a name are supported in the
limit on $X$, tracing it with zero average error realizes
the diagonal joining over that name. Theorem~\ref{th:mu}
shows that this can fail for prefix averages even over
an ergodic law. In fact the unshifted weights realize
every self-joining in the indicated systems. For the
shifted ones, Theorem~\ref{th:phase} gives a sharp
criterion using the parity of pairs of nonzero sites.
It allows a dense set of self-joinings and excludes
every ergodic one.

For uniform logarithmic averages we prove
a positive tracing theorem in Section~\ref{sec:log}.
We then ask for the realization of an arbitrary invariant
joint law. Sections~\ref{sec:lift} and~\ref{sec:components}
give an exact criterion in terms of the base measure.
Even when both systems are full shifts, an infinite
mixture of periodic laws may obstruct lifting.

\section{Parity at successive scales}\label{sec:rules}

For the opening example, a copy followed to within zero
average error would have to put most of its ones on the
correct parity in every sufficiently late dyadic interval.
We want to prohibit persistent success of this kind.
The difficulty is to do so at \emph{every} translate
and still be able to correct a concatenation with very
few changes in each word. We first count the places
at which a correction might be needed.

\subsect{Conflicting origins}
Set $c=9/32$. For $t\in\Z$ and $s\ge0$, write
\[
     I_s(t)=[t+2^s,t+2^{s+1}),\qquad
     e_s(t)=t+1+s\bmod 2 .
\]
Intervals of sites are intersected with $\Z$. In a binary
name $w$ with no adjacent ones, a level $s$ is \emph{good}
at $t$ if every subinterval of $I_s(t)$ of length at
least $2^{s-2}$ has more than a fraction $c$ of its
sites occupied by ones at parity $e_s(t)$. The denominator
counts sites of both parities. The inequality $c>1/4$
is essential in the next argument.

\begin{lem}\label{lem:packing}
Let $8\le i<J-2$. Let $E$ be any set of origins at which
all levels $i,\ldots,J-1$ are good. In every interval of
length $2^{J-2}$ the union of the $I_i(t)$ for $t\in E$
occupies at most $8\cdot2^i$ sites.
\end{lem}

\begin{proof}
Suppose $t,t+d\in E$ have the same parity and
$2^i\le d<2^{J-2}$. Choose $q$ least with $2^q\ge d$.
Then $i\le q\le J-2$. The intersection of
$I_{q+1}(t)$ and $I_q(t+d)$ is the interval
\[
                 [t+2^{q+1},t+2^{q+1}+d).
\]
Its length is at least one quarter of either length.
The two required parities are opposite. The intersection
would contain more than $2cd>d/2$ ones, impossible since
$d$ is even and no two ones are adjacent.

In any interval of length $2^{J-2}$ the origins of each
parity therefore lie in a single interval of length $2^i$.
The origins whose $I_i(t)$ meet a given interval of length
$2^{J-2}$ are covered by two intervals of that length.
There are at most four groups, each covering at most
$2\cdot 2^i$ sites at level $i$.
\end{proof}

\subsect{Counting long strings of zeros}
The lemma makes it cheap to break a long run of good
levels by erasing the ones at its first level. It does
not guarantee that the word paying for the erasures is
long. A run might begin in one short word and continue
through several others. We will make an empty space
between words costly for such a run. A space of length
$G$ will force its initial word to have length comparable
to at least $G2^{2i}$. The resulting costs will add up
as $\sum_i O(2^{-i}/G)$.

The weights of Theorem~\ref{th:mu} already have arbitrarily
long strings of zeros. We therefore count their frequency.
For a binary name $w$ let $Z_R(w,I)$ count the starts of
$0^R$ lying \emph{entirely} in $I$. Put $R_l=256\cdot2^l$.
We record the numerical margins
\begin{equation}\label{eq:margin}
        \frac14<c<\frac7{24}<p-2^{-8}<p<\frac12 .
\end{equation}
Indeed, isolating $2,3,5$ gives
$p\ge (1/2)(7/9)(23/25)(5/6)$, since
$\sum_{m\ge7,\ m\ {\rm odd}}2/(m^2-1)=1/6$.

\begin{defn}\label{def:rules}
In addition to $11$, forbid the following simultaneous
conditions in $w$ at any $t\in\Z$, for any integers
\begin{equation}\label{eq:indices}
             i\ge8,\qquad h\ge 2i+12,\qquad j\ge 2h+12 .
\end{equation}
Here $I_s=I_s(t)$.
\begin{enumerate}
\item All levels $i,\ldots,j-1$ are good. At level $j$
there are at least $(p-2^{-i})2^j$ ones of parity $e_j(t)$.
\item For every $h\le s\le j$ we have
$Z_{R_{2i}}(w,I_s)<2^{-2i}2^s$.
\item For every $8\le l\le h$ we have
$Z_{R_l}(w,I_j)<2^{-l}2^j$.
\end{enumerate}
The resulting binary subshift is $X$. For the ternary
subshift $\Xx$ of Theorem~\ref{th:mu} these rules
apply to $w=D(x)$, where $D(x)_n=|x_nx_{n+2}|$.
In the binary case write $D(x)=x$.
\end{defn}

The three indices allow three successive choices. To
exclude tracing of the arithmetic example, we will first
choose $i$ so that all later levels are good. We can then
wait until a \emph{fixed} word $0^{R_{2i}}$ is rare
enough at every later level, beginning at $h$. At the
last level $j$ we check a longer, still finite list.
No rate of convergence of word frequencies is needed.
Conversely, when constructing approximate traces, the
last condition lets us exclude every large $h$ by
planting a small number of long zero strings.

All tests are finite and invariant under simultaneous
translation of the word and the origin. Erasing ones
can only destroy occurrences of the forbidden conditions.
In the ternary case setting $x_n$ to zero can only erase
ones in $D(x)$, and it certainly erases a one at $n$ if
there was one there. Both systems are hereditary in
this sense. Any binary name supported on one parity
belongs to $X$, since two consecutive good levels
require opposite parities. This gives both alternating
phases and entropy at least $(\log 2)/2$ in each system.
A word from either language extended by zeros is admissible,
by erasing the other symbols of a point containing it.

\section{A sharp bound on the free space}\label{sec:spacing}

\begin{prop}\label{prop:upper}
For $Z=X$ or $\Xx$, one can use $G=O(1/\eta)$ free
sites to join any countable family of prescribed words
with at most $\eta$ times the length of each word in
errors. If the family with its words repeats with period
$n$, the point can be taken fixed by $\sigma^n$.
\end{prop}

\begin{proof}
Take $K\ge9$ least with $32\cdot 2^{-K}\le\eta/2$ and set
\[
              G=2^{K+15},\qquad
              H=R_K2^K/16=16\cdot2^{2K}.
\]
Place the words with zeros elsewhere. Ones in the derived
name $w=D(x)$ come from single words, also for the ternary
alphabet, since $G>2$. No $11$ has been created.
Any forbidden pattern must see ones from at least two
words. Otherwise the same pattern would occur with just
one isolated word and zeros elsewhere.

\subsect{First erasures}
In each prescribed word take consecutive portions of
length $H$ starting at the left end and discard any
short remainder from this partition. In each full
portion set its first $2R_K$ letters to zero. This costs
at most $2R_K/H=32\cdot2^{-K}$ times the length of
each word. Form $w$ again.

Every interval of length $4H$ now contains $2R_K$
successive zeros of $w$. Otherwise, since $G\ge2R_K$,
it meets a single word on at least $4H-4R_K$ sites
and so contains a full portion. Consequently for
$|I|\ge16H$,
\[
 Z_{R_K}(w,I)\ \ge\ R_K\left\lfloor\frac{|I|}{4H}\right\rfloor
           \ \ge\ \frac{R_K}{8H}|I|>2^{-K}|I|.
\]
If $h\ge K$, then $2^j\ge 2^{2K+12}\ge16H$,
contradicting condition 3 of Definition~\ref{def:rules}
at $l=K$.

\subsect{Locating a pattern that remains}
Fix any remaining occurrence. Thus $h<K$.
If the union of its levels $i$ through $q\le j$
contains a whole gap of $G$ zeros, then
\begin{equation}\label{eq:long}
                        2^q\ge G2^{2i}/4.
\end{equation}
Indeed the part preceding level $h$ has length less
than $2^h<G$. No level $s\ge h$ in the occurrence
can lie wholly inside the gap. We have
$R_{2i}\le2^{s-4}$ and a zero level would violate
condition 2. Thus at most two levels from $h$ onward
meet the gap. The number of its sites in level $s$
is at most $R_{2i}+2^{s-2i}$, by counting the wholly
included strings. Hence
\[
                 G\le 2^h+2R_{2i}+2\cdot2^{q-2i},
\]
which gives~\eqref{eq:long} since $2^h+2R_{2i}<G/2$.

Set $J_i=\log_2 G+2i-4$. There must be a whole gap
between the two contributing words. It follows first
that $j\ge J_i$ and second that the ones on levels
$i,\ldots,J_i-1$ all belong to one word. This word
contains more than $c2^{J_i-1}$ ones on level $J_i-1$
alone.

\subsect{Second erasures}
For each $i$, collect the origins of actual occurrences
with initial index $i$ after the first erasures. Mark
every one of $w$ at level $i$ of those origins. Erase
$x$ at the marked sites. This destroys all the occurrences,
and erasure cannot create new ones.

Lemma~\ref{lem:packing} bounds the marks for $i$ in
each interval of length $2^{J_i-2}$ by $8\cdot 2^i$.
Any word hit by such marks has length $m\ge2^{J_i-4}$
by the preceding paragraph. Its proportion of marks
for $i$ is at most
\[
    \frac{8\cdot2^i}{m}
      \left(\frac{m}{2^{J_i-2}}+1\right)
        \le 160\cdot 2^{i-J_i}.
\]
Summing over $i\ge8$ gives at most
$2560\sum_{i\ge8}2^{-i}/G=20/G$. Together the two
steps cost less than $\eta$ in each word. Both steps
commute with translation of the entire prescription.
This gives the assertion about periods.
\end{proof}

\begin{prop}\label{prop:lower}
For all sufficiently large $n$, two words of lengths
at most $n$ in either language can fail to join exactly
across a gap of at least $c_0n$ for some absolute $c_0>0$.
In particular $G_Z(\eta)\gg 1/\eta$ for $Z=X,\Xx$.
\end{prop}

\begin{proof}
We prepare a word which follows every required parity
but always falls short of the terminal density. On
$I_s(0)$, $s\ge0$, put ones only at parity $1+s\bmod 2$.
Along that parity repeat seven ones and five zeros in
the binary case, and eight ones and four zeros in the
ternary case. In both cases erase the first and last
three sites of the level and put zeros at all nonpositive
sites. Denote the result by $v$.

In the ternary case $D$ takes adjacent pairs along
the chosen parity, leaving seven ones per period of
twenty-four sites in the interior. Thus in either case
on every subinterval of length $b$ of a level the number
of ones of $D(v)$ differs from $7b/24$ by at most $40$.
There is no $11$ in $D(v)$. Any interval of length $2^j$
meets at most $j+3$ nonempty level pieces, so the number
of ones is at most
\[
                (7/24)2^j+40(j+3)<(p-2^{-8})2^j
                         \qquad(j\ge28)
\]
by the numerical estimate preceding Definition~\ref{def:rules}.
This covers every possible terminal level, proving
admissibility.

Fix $i=18$, $h=48$, $j\ge108$ and $g=2^{j-2i-4}$.
Prescribe $v$ on $[1,2^j-g)$ and the perfectly alternating
word of parity $e_j(0)$ on $I_j(0)$. Both are admissible.
In an exact joining, levels $i,\ldots,j-1$ would all be good.
For the levels before $j-1$ the tested lengths are at least
$2^{i-2}$ and $7/24-40/2^{i-2}>c$. On level $j-1$
the loss, including the discrepancy $40$, gives the
lower bound $7/24-(g+42)2^{3-j}>c$ for the proportion.

The strings of zeros of $D(v)$ on these levels have
length less than $100$ by the periodic description.
At level $j-1$, even counting all starts whose strings
meet the last $g+2$ sites gives at most
$g+2+R_{2i}<2^{j-1-2i}$. The terminal level is perfect
except possibly at the last two derived sites. It passes
the density test and contains no tested zero string.
This is a forbidden occurrence at zero. Taking
$2^j\le n<2^{j+1}$ proves the first assertion. With
$n=\lfloor1/(2\eta)\rfloor$ all permitted error counts
are less than one.
\end{proof}

\subsect{From letters to orbits}
The construction gives topological mixing and dense
periodic points. To join two fixed words exactly at
any sufficiently large distance, take $\eta$ less than
the reciprocal of both lengths. To obtain a periodic
point through a given word repeat this prescription
at any sufficiently large period.

Here are the details for partial specification. Normalize
a compatible metric to be at most one. Given $\eps>0$,
choose $r$ so that agreement on $[-r,r]$ gives distance
less than $\eps$. Enlarge every prescribed segment of
a point on $[a,b)$ by $r$ on both sides. If the original
length is $m$, the proportion of dates at which tracing
can fail is at most
\[
           (2r+1)\eta(m+2r)/m\le (2r+1)^2\eta .
\]
Choose $\eta$ to make this less than $\eps$ and require
spacing $M=G+2r$. For finitely many segments at
nonnegative times with last right endpoint $b_*$, every
$n\ge\max(N,(1+\eps)b_*)$ leaves a final gap of size
at least $M$ if $N$ is large enough, since
$n-b_*\ge n\eps/(1+\eps)$. Repeat the enlarged data
with period $n$. This proves the required tracing on
each segment with a point fixed by $\sigma^n$. We can
therefore use all multiples of any prescribed positive
integer for the set of periods in \cite[Definition~4.2]{Yaari}.

For partial shadowing, use the same orbit tracing
construction with tolerance $\alpha$ small compared
with $\eps$. Split a finite sequence into blocks of
length $L$ large compared with $M/\alpha$. Omit the
last incomplete block and every block containing a
step of error at least $\delta$ in its interior.
If $\delta$ is small enough, the orbit starting at the
first point of any remaining block follows it within
$\alpha$ for $L$ dates, by uniform continuity over
this fixed horizon. Use its first $L-M$ dates as a
prescription. For $n$ sites the total omitted fraction
is at most
\[
                   L/n+L\delta+M/L.
\]
Choose a large lower bound on $n$ and then decrease
$\delta$ further so that all shorter sequences have
every step good and can be traced directly over the
bounded horizon. Taking $2\alpha<\eps$ and the omitted
fraction plus $\alpha$ less than $\eps$ proves partial
shadowing.

For an infinite sequence with step errors of upper
prefix average less than $\delta^2$, the upper density
of steps of error at least $\delta$ is at most $\delta$.
Use the same block construction with the countable
prescriptions of Proposition~\ref{prop:upper}. The upper
prefix average tracing error is at most
$3\alpha+L\delta+M/L$, which can be made less than
$\eps$ by the same order of choices. This gives average
shadowing.

\section{When the limit belongs to the subshift}\label{sec:failure}

For two names $x,z$ on the same finite alphabet, write
\[
 \Bb(x,z)=\limsup_{N\to\infty}P_N\ind_{x\ne z},
 \quad
 \Ww(x,z)=\limsup_{H\to\infty}\sup_{m\ge0}
       \frac1H\sum_{n=m+1}^{m+H}\ind_{\{x_n\ne z_n\}} .
\]
Here $\ind_{x\ne z}$ denotes coordinatewise disagreement.
We call the second the Weyl pseudometric on the positive
half-line. The first induces the same uniform structure
as the Besicovitch pseudometric from any compatible
metric on the shift. Disagreement at zero forces a fixed
positive distance by compactness. In the other direction,
agreement on a large finite window forces small distance
and each disagreement spoils only a bounded number of
windows. The same proof works for uniform interval averages.

\begin{lem}\label{lem:finite}
Let $Z$ have $G_Z(\eta)<\infty$ for every $\eta>0$.
For every $\alpha>0$ there are $l,N$ and $\delta>0$
such that every word of length $n\ge N$ with at most
$\delta n$ starts of inadmissible $l$-words inside it
differs from an admissible word of the same length at
at most $\alpha n$ sites.
\end{lem}

\begin{proof}
Take $G=G_Z(\alpha/4)$, $l$ large compared with
$G/\alpha$ and tile with $l$-words separated by $G$
sites. Discard the final remainder and all bad tiles.
The discarded tiles, the spaces and the remainder
together cost at most $l\delta n+Gn/l+l+G$.
Choose $\delta$ small and $N$ large, then join the
good tiles.
\end{proof}

\begin{prop}\label{prop:closure}
Under the hypotheses of Lemma~\ref{lem:finite} a name
$z$ belongs to the closure of $Z$ in $\Bb$ if and only
if every inadmissible word occurs with prefix frequency
zero in $z$. The same statement holds for $\Ww$ and
uniformly vanishing frequencies on long intervals.

Suppose in addition that any two admissible words of
lengths at most $n$ join exactly across every gap of
length at least $s(n)$, where $s(n)=o(n)$. Then each
name in the $\Bb$-closure has a representative in $Z$
at distance zero. In particular $Z$ has asymptotic
average shadowing.
\end{prop}

\begin{proof}
For necessity a forbidden word of length $l$ requires
a discrepancy at one of $l$ sites. For sufficiency use
the fixed tiling from the proof of Lemma~\ref{lem:finite}
along the entire half-line. Countably many prescriptions
with the same tolerance and spacing are allowed by
compactness. For fixed $l$, bad tiles take up a vanishing
fraction of sites in the respective averages. In the
uniform case at most two more partial tiles at the ends
of a window have to be discarded.

For the second assertion, let every forbidden word have
prefix frequency zero. Its frequency on $[2^m,2^{m+1})$
tends to zero as well. Lemma~\ref{lem:finite} gives
an admissible word on this interval with $o(2^m)$
changes. Starting at a sufficiently large $m$ with
an arbitrary admissible prefix, keep that prefix and
join the new word exactly after sacrificing its first
$s(2^m)$ sites. Both prescribed lengths are at most
$2^m$. Iterate, preserving all earlier sites, and complete
to the left by compactness. The resulting error on
each such interval is $o(2^m)$, hence $o(N)$ on every
prefix, including those ending inside an interval.

Finally, given a sequence of points $z_n\in Z$ whose step
errors have prefix mean zero, put $z(n)=(z_n)_0$.
For every fixed $r$,
\[
           z(n+t)=(z_n)_t\quad (|t|\le r)
\]
outside a set of $n$ of density zero. Indeed it suffices
that all steps in this neighborhood give agreement on
$[-r,r]$ between the shifted point and the next point.
Steps violating this have density zero. Thus every
forbidden word has frequency zero in $z$, and a point
equal to $z$ in $\Bb$ traces the original sequence
with average error zero.
\end{proof}

In particular $G_Z(\eta)=o(1/\eta)$ gives the second
hypothesis with $s(n)=G_Z(1/(2n))$, since each of the
two individual error counts must be zero. This proves
the positive assertion of Theorem~\ref{th:sharp}.

\subsect{A limit outside the subshift}
We give a criterion that will also exclude the extremal
arithmetic correlations. An extra one in a response can
only help meet the forbidden conditions. We therefore
only need to control missed ones.

\begin{lem}\label{lem:miss}
Suppose a binary name $z$ has ones only at parity
$e_s(0)$ in each $I_s(0)$. Suppose that on subintervals
of length at least $2^{s-2}$ their lower density is
at least $p-o(1)$ uniformly as $s\to\infty$, and for
each fixed $l\ge8$,
\begin{equation}\label{eq:gaps}
      \limsup_{s\to\infty}2^{-s}Z_{R_l}(z,I_s(0))<2^{-l}.
\end{equation}
Then no $w\in X$ misses only $o(N)$ of the ones of $z$
on $[1,N]$.
\end{lem}

\begin{proof}
If it did, there would be $o(2^s)$ misses at level $s$.
Choose $i\ge8$ so that all levels $s\ge i$ of $w$
are good at zero. For each fixed $l$, the number of
additional strings of length $R_l$ of zeros at level
$s$ is at most $R_l$ times the number of misses.
Apply~\eqref{eq:gaps} first at $l=2i$ to choose
$h\ge2i+12$ so that condition 2 holds on all levels
from $h$ onward. Now use it at all $8\le l\le h$ to
choose $j\ge2h+12$ satisfying condition 3. The terminal
density requirement holds for all sufficiently large
$j$ since $i$ is fixed. This gives a forbidden occurrence.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:sharp}]
Take the name in the opening paragraph. It meets all
the hypotheses of Lemma~\ref{lem:miss} and hence has
no representative in $X$ at $\Bb$-distance zero.
The same holds in $\Xx$ since $D$ preserves the alternating
phases and transfers a discrepancy to at most two sites.
A window of length $H$ meets $O(1+\log H)$ dyadic cuts,
uniformly in its position. Thus every forbidden word
has vanishing uniform frequency in this name.
Proposition~\ref{prop:closure} supplies points of either
system approaching it even in $\Ww$. These form a
Cauchy sequence with no limit in the system for either
pseudometric.

Follow the corresponding alternating orbit on each
dyadic interval. Its step errors vanish outside the
cuts, and a trace with prefix average error zero would
have to represent the name in $\Bb$. Thus asymptotic
average shadowing fails. The other claims follow from
Section~\ref{sec:spacing} and the frequency calculation
in the opening paragraph.
\end{proof}

\section{Two weights with the same word frequencies}\label{sec:arithmetic}

We prove the prefix assertions of Theorem~\ref{th:mu}
and identify the input laws. A key point is that maximizers
for the signed correlation would have to preserve pairs
of squarefree sites, even though they could put arbitrary
symbols at the other sites.

\subsect{The frequency of long gaps}
For independent uniform residues $U_q$ modulo $q^2$,
put
\[
 A_n=\prod_q\ind_{\{U_q+n\not\equiv0\bmod q^2\}},
              \qquad B_n=A_n A_{n+2}.
\]
The products decrease to well-defined indicators. We
have $\E A_0=\rho$, $\E B_0=p$. Any fixed finite
pattern of $\mu^2$ and $M$ has the limiting frequency
given by $A$ and $B$. Truncating at primes $q\le P$
gives this by the Chinese remainder theorem. The number
of missed exclusions at each fixed nonnegative offset
$d$ is bounded by $(N+d)\sum_{q>P}q^{-2}$ up to $N$.
The same argument applies at other fixed offsets upon
ignoring an initial interval. This is the usual squarefree
law, see also \cite[Theorems~3.1 and 4.1]{ELR}.

We need an upper bound for the probability of a string
of zeros in $B$ at the specific lengths of
Definition~\ref{def:rules}. The following calculation
also controls the covariances on intervals away from zero.

\begin{lem}\label{lem:sieve}
For every interval $I$ of integer lags,
\[
        \abs{\sum_{d\in I}(\E B_0B_d-p^2)}\le1 .
\]
In particular $\mathbb P(B_1=\cdots=B_R=0)\le 9/(4p^2R)
<36/R$.
\end{lem}

\begin{proof}
First work with finitely many primes. The factor at $q$
in the two-site expectation for $B$ is
\[
  1-\frac4{q^2}+
  \frac{2\ind_{\{q^2\mid d\}}+
      \ind_{\{q^2\mid d+2\}}+\ind_{\{q^2\mid d-2\}}}{q^2}.
\]
For $q=2$ the last two indicators coincide and both count.
Each factor is a convex combination of progression
indicators, including the constant one for modulus one.
By coprimality their product is another such combination.
Each progression has discrepancy at most one from its
mean on $I$. The periodic mean of the product is the
square of the mean of the truncated $B$, by averaging
a full period of the second translate. Take the limit
for fixed $I$.

To bound the variance, sum the covariance bound on
$[1,b]$ for $b=1,\ldots,R-1$. This gives
\[
 \operatorname{Var}\left(\sum_{n=1}^R B_n\right)
        \le Rp(1-p)+2(R-1)\le 9R/4 .
\]
Apply Chebyshev's inequality at deviation $pR$ and use
$p>1/4$.
\end{proof}

\subsect{Missing endpoints}
On a dyadic interval $I_s(0)$ the shift $r(n)$ is
constant. The ones of $u$ lie at the required parity.
Their proportion on every subinterval of length at
least $2^{s-2}$ tends uniformly to $p$, by subtracting
two prefix counts. For each fixed $l$, the frequency
of $0^{R_l}$ tends to its probability for $B$, at most
$36/R_l<2^{-l}$ by Lemma~\ref{lem:sieve}. Thus $u$
satisfies Lemma~\ref{lem:miss}. If $P_N(uw)\to p$
with $w\in X$, the number of missed ones would be
$o(N)$, a contradiction.

The prefix mean of $|a|$ is $\rho$ by the same
translation argument. If $P_N(ax)\to\rho$ with
$x\in\Xx$, then $P_N(|a|-ax)\to0$.
Each disagreement at a nonzero site costs at least one.
Outside the exceptional sites, their translates by $-2$
and the two sites preceding each dyadic cut, every one
of $u$ gives a one of $D(x)$. This contradicts
Lemma~\ref{lem:miss} again. Negating $x$ excludes
$-\rho$.

In contrast, $M$ extended by zeros to the left belongs
to $X$ since its ones occupy one parity. The zero
extension of $\mu$ belongs to $\Xx$ by the same
observation for its derived name. They attain their
positive endpoints, and $-\mu$ attains the negative one.

\subsect{Attaining every interior value}
Fix an irrational $\theta$ and $0\le b<1$. In $u$ or
$a$ keep the symbol at $n$ only if
$\{\theta n\}<b$. Erase also the sites within a fixed
distance $L\ge3$ of every power of two and the first
$L$ sites. Complete by zeros. The prefix averages
of the correlations with the retained names are $bp$
and $b\rho$. Indeed, upon truncation of the squarefree
tests, the rotation is uniformly distributed in each
residue class. The tail error is bounded as above,
also for the two possible shifts. The additional
erasures have density zero for every fixed $L$.

To see that some $L$ suffices for admissibility, observe
that
\begin{equation}\label{eq:uniform-sieve}
 \limsup_{H\to\infty}\sup_{m\ge0}
 \frac1H\sum_{m<n\le m+H}u_n\ind_{\{\{\theta n\}<b\}}
                       \le bp .
\end{equation}
For either fixed shift, the truncated mask bounds the
true mask from above. Equidistribution of the rotation
on each progression is uniform in the initial phase,
by continuous majorants and minorants of the interval
indicator and unique ergodicity. For any fixed error
tolerance apply the estimate on every sufficiently
long piece of constant shift. There are $O(1+\log H)$
pieces. Those shorter than the fixed threshold
contribute $o(H)$ sites uniformly. Finally let the
prime cutoff tend to infinity. The same argument gives
the two prefix means just asserted, using the prefix
tail bound for the reverse inequality.

The derived name is bounded by the summand
in~\eqref{eq:uniform-sieve}, in the ternary case because
the sites near cuts have been erased. This holds for
all $L\ge3$. Zero extension on the left preserves
the uniform upper estimate. Since $bp<p$, for all
$i$ beyond a fixed $i_0$ no terminal level with
$j>i$ can pass the density test. For $i<i_0$, the
first two good levels would need opposite parities
within $3\cdot2^i$ sites. Each retained piece uses
only one parity in its derived name, so taking $L$
large rules this out and also excludes $11$.
The unshifted weights can simply be thinned by the
same rotation using heredity. Sign symmetry gives the
negative values. The elementary bounds by $|v|$
and nonnegativity for binary weights finish the
prefix calculation.

\subsect{The full input laws}
For a word of length $l$, the counts in the first
$N$ sites for $a$ and $\mu$ differ by $O_l(1+\log N)$.
Within each piece the counts telescope under a shift
by one and only the windows crossing cuts remain.
The same holds for $u$ and $M$. The binary law is
that of $B$. The signed law is that of
$(A_n\epsilon_n)$ with independent fair signs
$\epsilon_n$ independent of the residues. We recall
the input for the last identification.

Theorem~1 of \cite{V} includes the mixed M\"obius
statement. Here is also the reduction to its Liouville
case. Write $\mu=\lambda\mu^2$ with $\lambda$ the Liouville
function. By \cite[Theorem~1]{V} any nonempty product
of $\lambda$ at distinct translates averages to zero
on each fixed arithmetic progression. On substituting
$n=kt+d$ the leading coefficients are positive and
the corresponding affine forms have distinct roots.
Thus the same cancellation holds when multiplying by
a function of a finite truncated mask, which is periodic.
Remove the truncation by the tail estimate above. The
resulting mixed moments, with powers $0,1,2$ at each
site of $\mu$, determine the word probabilities and
give the stated signed law. See also
\cite[Lemma~4.6]{EKLR}.

Addition of one on the product of the residue groups
is ergodic for Haar measure, by its transitivity on
each finite quotient of the displayed product given
by finitely many coordinates. The product with an
independent Bernoulli shift is ergodic since the latter
is mixing \cite{Walters}. The two laws are factors
of these systems. They are supported on $X$ and $\Xx$
respectively by the unshifted names already exhibited.
All four genericity assertions extend to uniform
logarithmic averages by the next observation.
\begin{lem}\label{lem:partial}
If $P_N f\to b$ for a bounded sequence $f$, then
$L_{U,V} f\to b$ uniformly as $V/U\to\infty$.
\end{lem}
\begin{proof}
For $S(t)=\sum_{1\le n<t}(f_n-b)=o(t)$, partial summation
bounds the centered sum with weights $1/n$ by
\[
          |S(V)|/V+|S(U)|/U+
                 \int_U^V |S(t)|t^{-2}\dd t .
\]
The part beyond a fixed large cutoff is bounded by
$\eps\log(V/U)$ for the integral and $O(1)$ for the
boundary terms. Divide by $\log(V/U)+O(1)$ and let
$\eps$ decrease to zero.
\end{proof}

The same lemma gives every entry in the logarithmic
column of Theorem~\ref{th:mu} except for the deleted
endpoints. Their recovery uses a different kind of
tracing.

\section{Which joinings occur on prefixes?}\label{sec:prefix}

We first write a response in a full shift. We then
examine which features of its distribution allow us
to correct it at a set of density zero. Throughout, a
joining over $\nu$ with a subshift $Z$ means an invariant
law on the product with first marginal $\nu$ and second
marginal supported on $Z$. The base $(Y,S)$ may be any
compact metric space with a homeomorphism.

\subsect{Fitting one interval}
We metrize weak convergence on each compact space of
probabilities by a weighted sum of absolute errors on
a dense sequence in the unit ball of continuous functions,
with weights $2^{-a}$ for $a\ge1$. Denote these metrics
by $d$. They are bounded and convex under simultaneous
averaging. For laws of free words we always use the
ambient product with the full shift, viewing measures
on $Y\times Z$ as measures on that product. Put $\delta(w)=\sum_n|w_n-w_{n-1}|$ for
probability weights extended by zero off their support.

\begin{lem}\label{lem:fit}
On finite intervals $J$ let $w$ be probability weights
with $\delta(w)\to0$. Let $\xi_J$ be invariant probabilities
on $Y\times Z$ with first marginals at distance tending
to zero from $\sum_{n\in J}w_n\delta_{S^ny}$.
One can write a free word $z_J$ on $J$, using the alphabet
of $Z$, so that
\[
       d\left(\sum_{n\in J}w_n
            \delta_{(S^ny,\sigma^n z_J)},\,\xi_J\right)\to0.
\]
Here $z_J$ is completed arbitrarily in the full shift.
\end{lem}

\begin{proof}
If this fails along some subsequence, pass to a further
one with $\xi_J\to\xi$. Write $\nu'$ for its first
marginal. It suffices to achieve any fixed accuracy
on a finite list of continuous tests $F$ of norm at
most one. Approximate them by tests depending only on
$[-r,r]$ in the second coordinate. Fix a large $l$
compared with $r$, then a large $H$ compared with $l$.
Split $J$ into blocks of length $H$. Dropping the
remainder costs at most $H\max w_n=o(1)$. Replacing
the weights by their means within blocks costs at most
$H\delta(w)$ in $\ell^1$.

Choose a finite Borel partition of $Y$ with
$\nu'$-null boundaries in whose atoms the first $l$
iterates are uniformly close. In each block choose
a uniform phase modulo $l$ and place words of length
$l$ at all starts with this phase that fit in the block.
At such a start $n$, sample from $\xi$ conditional
on the first coordinate being in the atom of $S^ny$.
Copy the first $l$ letters of the sampled second
coordinate. Fill remaining sites and zero-mass atoms
arbitrarily. Perform the sampling independently across
blocks.

For clarity, let $g(v)$ be the conditional expectation
given the atom of $v$ of
\[
                  \frac1l\sum_{t=0}^{l-1} F\circ(S\times\sigma)^t
\]
under $\xi$, with value zero on null atoms.
The expectation of the weighted test average differs
from the weighted average of $g(S^ny)$ by at most
\[
            O(r/l+l/H)+\omega+o(1),
\]
where $\omega$ is the oscillation from the chosen
first-coordinate accuracy. Indeed each possible full
start has probability $1/l$, at most $2r$ sites per
word need be omitted at its ends, and at most $2l$
sites per block are lost at the block boundaries.
The weight of starts in null atoms tends to zero.
By the boundary condition, the weighted average of
$g$ tends to $\int F\dd\xi$.

After the omissions, the variance of each test average
is at most the largest block mass, by independence
across blocks. This tends to zero, so a single realization
works for all tests on the list. Choosing the fixed
parameters for the required accuracy contradicts failure.
A change of completion affects only a bounded number
of end sites for each fixed radius, at cost $o(1)$.
\end{proof}

\begin{cor}\label{cor:free}
If $y$ is generic for $\nu$ on prefixes and $\xi$ is
a joining over $\nu$ with $Z$, there is a name $z$
in the full shift on the alphabet of $Z$ for which
$(y,z)$ is generic for $\xi$ on prefixes.
\end{cor}

\begin{proof}
For a fixed $q$, divide each $I_m(0)$ into $q$ intervals
of lengths as equal as possible. The empirical laws of
the base on these intervals converge uniformly among
the $q$ choices to $\nu$, by subtracting prefixes.
Apply Lemma~\ref{lem:fit} with uniform weights and target
$\xi$. Let $q=q_m$ tend to infinity slowly enough that
all $q_m$ errors tend uniformly to zero, with
$q_m\le 2^{m/2}$. This is possible by using each $q$
only beyond a threshold ensuring errors below $1/q$.
Concatenate the words. The final incomplete interval
has length $o(N)$ on every prefix of length $N$, and
the completion errors for each fixed test tend to zero.
\end{proof}

\subsect{Two ways to correct the response}
For $Z=X$ or $\Xx$, let $C_e(z,J)$ count the ones of
$D(z)$ at parity $e$ in an interval $J$. The following
bounds only concern counts on a macroscopic scale.

\begin{lem}\label{lem:repair}
Suppose every inadmissible word of $Z$ has frequency
zero on prefixes of $z$. Suppose also that for some
$b_0,b_1\ge0$,
\begin{equation}\label{eq:counts}
       C_e(z,J)\le b_e|J|+o(N)
         \quad (J\subset [1,N],\ e=0,1)
\end{equation}
uniformly over intervals. If either
$\min(b_0,b_1)<c$ or $\max(b_0,b_1)<p$, there is a point
of $Z$ equal to $z$ at density one.
\end{lem}

\begin{proof}
Apply Lemma~\ref{lem:finite} on each $[B,2B)$, $B=2^m$,
to obtain a concatenation $v$ of admissible words,
one per interval, by changing $o(B)$ letters there.
The changes have density zero and each affects at most
two derived sites, so~\eqref{eq:counts} persists. Put
\[
 \Delta_B=B^{-1}+
       \sup_{e,J}\frac{(C_e(v,J)-b_e|J|)_+}{B+\max J},
 \qquad g_B=\lceil B\sqrt{\Delta_B}\rceil ,
\]
where $J$ ranges over nonempty intervals of positive sites.
Then $\Delta_B\to0$, separating bounded right endpoints
from the tail. In all sufficiently late intervals erase
the first $g_B$ letters, and set the entire earlier part
to zero. This costs density zero and separates the
surviving pieces by more than two sites.

Any violation must see derived ones across one of the
erased gaps $[B,B+g_B)$. If $L=2^j$ is the terminal
length, then $L\ge g_B/2$ and the right endpoint is
at most $B+2L$. On either of the last two levels, of
length $l=L/2$ or $L$, the count for parity $e$ is at most
\[
                 b_e l+2\Delta_B(B+L)=b_e l+o(l)
\]
uniformly as $B\to\infty$. Only the positive part of
the level needs to be counted. If $\min b_e<c$,
the two levels cannot both pass since they demand
opposite parities, provided we start sufficiently late.

If $\max b_e<p$, take $i_0$ with $p-2^{-i_0}>\max b_e$.
Starting sufficiently late excludes all violations with
$i\ge i_0$. For each of the finitely many remaining $i$,
mark all the derived ones on the first level of every
violation. For fixed $J>i+2$ the violations with $j<J$
can affect only bounded positive sites since the gaps
tend to infinity. Those with $j\ge J$ give at most
$8\cdot2^i$ marks per interval of length $2^{J-2}$ by
Lemma~\ref{lem:packing}. Letting $J\to\infty$ shows
that the marks have density zero. Erase at all their
sites. Heredity finishes the proof.
\end{proof}

\begin{prop}\label{prop:parity}
Suppose the prefix empirical laws of $(S^ny,n\bmod 2)$
converge with first marginal $\nu$. Then for every
joining $\xi$ over $\nu$ with $Z=X$ or $\Xx$, there is
an $x\in Z$ such that $(y,x)$ is generic for $\xi$ on
prefixes. This applies to $y=M$ and $y=\mu$.
\end{prop}

\begin{proof}
Let $f_e(v)$ be the conditional probability of phase
$e$ given $v$ under the indicated limit. On phase $e$
take the law $f_e(v)\xi(dv,dz)$. The resulting joint
law with the phase adjoined is invariant since
$f_{1-e}(Sv)=f_e(v)$ almost surely. Apply
Corollary~\ref{cor:free} to the extended base to get
a free response $z$ realizing this law. Then the counts
$C_e(z,[1,N])/N$ have limits $b_e$. Their sum is at
most $1/2$ because $D$ has no adjacent ones almost
surely under the response law. Subtracting two prefix
counts gives~\eqref{eq:counts}, and $\min b_e\le1/4<c$.
Every inadmissible word has frequency zero. Apply
Lemma~\ref{lem:repair} and forget the phase.

The arithmetic calculations in Section~\ref{sec:arithmetic}
give the same convergence with parity retained. The
finite residue test already includes the residue modulo
four, and the affine cancellation used for $\mu$ holds
on each of the resulting progressions.
\end{proof}

\subsect{A complete description for the shifted weights}
Take $(y,Z)=(u,X)$ or $(a,\Xx)$ and write $\beta$ for
the law of $y$. An invariant law with both marginals
$\beta$ is a self-joining. Under $\beta$, almost surely
the ones of $D(v)$ are nonempty and lie in one parity
$\phi(v)$. Indeed the derived law is that of $M$, and
has mean $p$ and is ergodic. The phase changes by one
under the shift. Define
\[
                Q(\xi)=\xi\{(v,w):\phi(v)=\phi(w)\}.
\]

\begin{thm}\label{th:phase}
A self-joining $\xi$ of $\beta$ is realized as the
prefix law of $(y,x)$ for some $x\in Z$ if and only if
\[
                             0<Q(\xi)<1 .
\]
The realizable self-joinings are dense in total variation
among all self-joinings and include no ergodic one.

Requiring $x$ also to be generic for $\beta$ on prefixes
gives the intervals $(0,p)$ and $(-\rho,\rho)$ of limiting
correlations for $u$ and $a$ respectively. With this
same marginal requirement the intervals for $M$ and
$\mu$ are closed.
\end{thm}

\begin{proof}
Let a free response $z$ realize $\xi$, as supplied by
Corollary~\ref{cor:free}. In every subinterval of
$I_s(0)$ of length at least $\alpha 2^s$ for fixed
$\alpha>0$, the proportions of derived ones of $z$ at
parities $e_s(0)$ and $1-e_s(0)$ respectively are
\begin{equation}\label{eq:phase}
           pQ(\xi)+o(1),\qquad p(1-Q(\xi))+o(1)
\end{equation}
uniformly as $s\to\infty$. To see this without assuming
continuity of $\phi$, use the two local tests
\[
  D(w)_0\ind_{\{\exists\, |l|\le R,\ l\equiv b\bmod 2,\
                         D(v)_l=1\}},\qquad b=0,1 .
\]
On such intervals each test average tends to its integral
for fixed $R$, by subtraction of prefixes. Outside
$O(R+1)$ boundary sites, the first test counts only
ones of the first parity, the second only ones of
the second parity. Here $D(a)$ agrees with $u$ away
from cuts. As $R\to\infty$ the integrals increase to
the two stated quantities. Agreement of phases is
invariant, so on either event of positive probability
the normalized second marginal remains $\beta$ by
ergodicity. The two lower bounds add to the limiting
total density $p$, proving~\eqref{eq:phase}.

If $Q(\xi)=1$, the density on the required parity
converges to $p$ on the tested subintervals at origin
zero. If $Q(\xi)=0$, the same holds at origin one,
which reverses the required parity while moving the
ends by just one site. In either case the frequencies
of every fixed zero string on the levels tend to those
of the pair mask by the second marginal. They satisfy
the strict bounds in~\eqref{eq:gaps}. The successive
choices of $i,h,j$ in Lemma~\ref{lem:miss} give a
forbidden occurrence in $D(z)$. Thus $z\notin Z$.

If $0<Q(\xi)<1$, take
$b_0=b_1=p\max(Q(\xi),1-Q(\xi))<p$. Formula~\eqref{eq:phase}
implies~\eqref{eq:counts}. Indeed discard $[1,\delta N)$
first. The remaining interval meets only a bounded
number of levels for fixed $\delta$. Use~\eqref{eq:phase}
on intersections long enough, losing at most
$\alpha$ times the level length for each short one.
Let $\alpha$ and then $\delta$ go to zero.
Lemma~\ref{lem:repair} supplies the response in $Z$.

Since phase agreement is invariant, every ergodic
self-joining is excluded. The product joining has
$Q=1/2$, so mixing any joining with an arbitrarily
small proportion of this product proves total variation
density.

For signs, the diagonal and its image by negating the
response give the two extreme correlations with $Q=1$.
The product gives zero. Their mixtures give all interior
values. In the binary case the diagonal gives $p$ with
$Q=1$ and the joining with the one-step shift gives
zero with $Q=0$, again yielding the interior. With the
original weights all these joinings are available by
Proposition~\ref{prop:parity}. The free-response
calculation of Section~\ref{sec:arithmetic} already
excludes the signed endpoints and the binary upper one
for the shifted weights.

For the binary lower endpoint we cannot assume that
the pair has a limiting law. Suppose the correlation
tends to zero and the response is generic for $\beta$.
On any sequence of subintervals as in~\eqref{eq:phase},
each limiting joint law has both marginals $\beta$
and integral of $v_0w_0$ equal to zero, by prefix
subtraction. Necessarily $Q=0$. On phase agreement,
if it has positive probability, both conditional
marginals are $\beta$ and the union of the ones
lies on one parity. By invariance the probability of
a one in the union at zero is at most $1/2$, so the
conditional overlap is at least $2p-1/2>0$. Thus every
subsequential law gives $Q=0$. The two local tests
above imply~\eqref{eq:phase} with $Q=0$ uniformly,
by extraction on any sequence of offending intervals.
The forbidden occurrence at origin one follows as before.
\end{proof}

The loss of the binary lower endpoint comes entirely
from the marginal requirement. Without it the zero
name suffices. For logarithmic averages even the
self-joinings of phase agreement zero or one will be
available.

\section{A trace on all logarithmic windows}\label{sec:log}

The failure of a prefix trace came from the need to do
well on \emph{every} sufficiently late dyadic interval.
With logarithmic weights one can afford occasional bad
intervals. They must be sparse even when the beginning of
the averaging window is chosen after seeing the orbit.

Say that a subshift $Z$ has the following extension bound
with constant $C$. For any two admissible words of lengths
$m,n$, their concatenation can be made admissible by changing
at most $Cm$ letters of the second word, leaving the
first word intact. The cost depends on the length of
the past, even if the new word is much longer.

\begin{lem}\label{lem:extend}
Both $X$ and $\Xx$ satisfy the extension bound with $C=34$.
\end{lem}

\begin{proof}
Keep the first word on $[1,m]$. Set the first $32m$
letters of the second word to zero, or the entire word
if shorter. Extend each of the two remaining pieces
separately by zeros. In the derived name of the right
piece, mark the first $m$ ones of each parity, or all
of them if fewer. Erase the letters of the right piece
at the marked sites and join. The derived name has
no adjacent ones and sees no pair crossing the gap.

A forbidden occurrence must use ones of both pieces.
Every level involved needs more than a fraction $c$
of ones, including the terminal level by~\eqref{eq:margin}.
The first level seeing a right one must be the initial
level $i$. Otherwise the preceding level sees only
left ones and has length less than $4m$. The combined
length of the two levels is less than $12m$, too short
to span the gap.

Thus level $i$ sees both sides and has length greater
than $32m$. Restore the isolated right piece as it
stood before marking, removing the left piece. Consider
any tested subinterval of level $i$ which loses a left
one of the required parity. Its length exceeds $8m$,
so the left ones alone could not make it good.
It must contain a surviving right one of that parity.
It therefore contains all the first $m$ right ones
of this parity that were marked. These are restored,
compensating for every lost left one. The other tested
subintervals lose no useful ones. Every later level lies
to the right of the left piece and can only gain ones,
so all its upper bounds on gap counts are preserved.
This would give the same forbidden occurrence in the
isolated right piece, a contradiction.
\end{proof}

Write $I_m=I_m(0)$ and $\ell_m f=L_{2^m,2^{m+1}}f$.
For a set $E$ of nonnegative integers write
\[
        d^*(E)=\lim_{b\to\infty}\sup_{s\ge0}
                  \frac{\card{E\cap[s,s+b)}}b ,
\]
the upper Banach density. The limit exists by subadditivity.
Call a set of positive integers logarithmically negligible
if its indicator has uniform logarithmic limit zero.

For a bounded sequence $f$ the convergence $L_{U,V}f\to a$
on all the specified windows is equivalent to
\begin{equation}\label{eq:dyadic}
        \frac1b\sum_{m=s}^{s+b-1}\ell_m f\to a
                  \qquad(b\to\infty),\quad\text{uniformly in }s.
\end{equation}
Indeed each complete dyadic interval has harmonic mass
$\log 2+O(2^{-m})$, and the two end pieces cost $O(1)$.
For $0\le f\le1$ and $a=0$, this is equivalent to
\begin{equation}\label{eq:ubd}
 d^*\left(\left\{m:2^{-m}\sum_{n\in I_m} f_n>\alpha\right\}\right)=0
                         \quad\text{for every }\alpha>0.
\end{equation}
The unnormalized harmonic sum on one interval is between
one half and one times the displayed ordinary average.
This last comparison uses nonnegativity.

\begin{thm}\label{th:log}
Let $Z$ satisfy the finite approximation conclusion of
Lemma~\ref{lem:finite} and the extension bound for some
$C$. For a name $z$ on its alphabet the following are
equivalent.
\begin{enumerate}
\item Every word outside the language of $Z$ occurs
in $z$ on a logarithmically negligible set.
\item Every limit of the logarithmic empirical laws
of $z$ along windows with $V/U\to\infty$ is supported
on $Z$.
\item A single point of $Z$ disagrees with $z$ on a
logarithmically negligible set.
\end{enumerate}
\end{thm}

\begin{proof}
The first two conditions are equivalent by compactness,
testing cylinders and noting that a fixed translate of
a negligible set is negligible. The third implies the
first by considering the positions of a missing word.

Assume the first condition. For $m,k\ge1$, call $k$
available at $m$ if the word on $[2^m,2^{m+k})$ can be
replaced by an admissible word using at most $2^m$
changes. Each fixed $k$ is available except on a set
of $m$ of upper Banach density zero. Indeed use the
finite approximation conclusion with $\alpha=2^{-k}$.
For the resulting length $l$, apply~\eqref{eq:ubd}
to the indicator of a bad $l$-word start. Outside
a finite union of translates of exceptional sets we
have a small enough fraction of bad starts in each
of the $k$ constituent intervals. This count includes
starts straddling their boundaries. The required
length threshold eliminates only finitely many $m$.

At $m$ take the largest available $k(m)\le m$.
The choice $1$ always works. Starting at $m=1$,
pass successively to $m+k(m)$. The set of starting
indices has upper Banach density zero. For fixed $K$,
starts with $k(m)<K$ have upper Banach density zero,
and the others are separated by at least $K$.
Now let $K$ increase.

Begin with an admissible letter at site one and append
the chosen words, using the extension bound after
each prefix. The previous letters stay fixed, so the
name extends to a point of $Z$ by compactness. In the
group starting at $m$ the number of changes is at most
$(1+C)2^m$. Its harmonic cost is at most $1+C$, even
on a part of this group. A window of logarithmic length
$T$ meets $o(T)$ groups uniformly, allowing one group
already in progress. This proves the third condition.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:mu}]
By Lemma~\ref{lem:extend} and Theorem~\ref{th:log},
$a$ and $u$ have representatives in the stated
subshifts with logarithmically negligible disagreement.
Their words away from the dyadic cuts are admissible,
so this step does not require the identification
of the signed law. Lemma~\ref{lem:partial} applied
to $|a|$ and $u$ gives the positive endpoints for
these representatives. A nonnegative sequence with
logarithmic mean zero has lower prefix mean zero, by
partial summation. Applying this to disagreement shows
that the same representatives attain the endpoints on
a subsequence of prefixes. Negation gives the other
signed endpoint.
\end{proof}

For prefix averages the diagonal joining of the signed
law over $a$ would force correlation $\rho$, by testing
the product of the two zeroth coordinates. It therefore
has no such realization. The same conclusion holds for
$u$ and its binary law using only the squarefree estimates.
We next treat all joinings for logarithmic windows.

\section{Lifting a prescribed joint law}\label{sec:lift}

We return to the setting of Section~\ref{sec:prefix}.
Given a uniformly logarithmically generic point $y$
of law $\nu$ in $Y$ and a joining $\xi$ over $\nu$
with $Z$, we ask for an $x\in Z$ such that $(y,x)$
is uniformly logarithmically generic for $\xi$.

There are two different choices of quantifiers here.
For any one prescribed sequence of windows of diverging
ratio, the normalized weights are asymptotically invariant
under translation. For a response system with weak
specification, \cite[Theorem~3.3]{Normal} gives a point
for that sequence. See also \cite{Models} for prescribed
averages in strictly ergodic models. Here the point must
work for \emph{every} such sequence at once. A window
witnessing failure can be chosen after the point.

For ordinary averages the full shift lifting theorem
of Kamae \cite{Ka73}, as stated in \cite[Theorem~1.2]{DW},
even keeps a prescribed subsequence. See also
\cite[Theorem~2.10]{CDS}. Kamae's work on vague
specification \cite{Kamae} allows a prescribed system
for an ergodic response marginal, as reviewed in
\cite[Introduction]{D}.
For weak specification and an ergodic response marginal,
Downarowicz and Weiss \cite[Theorem~1.3]{DW} obtain a
generic response with the pair quasi-generic. Downarowicz
\cite[Theorem~1.4]{D} treats arbitrary F{\o}lner sequences
in this last setting.

\subsect{The condition on the base}
Write $\pi$ for the ergodic decomposition of $\nu$, a
probability on the compact space of invariant probabilities
of $Y$. Put $K=\supp\pi$ in this compact space, including
any nonergodic limit points. Consider the following condition.
\begin{equation}\label{eq:criterion}
 \begin{gathered}
 \pi\text{ gives full mass to the isolated points of }K,\\
 \pi\text{ is the only probability on }K
                       \text{ with barycenter }\nu .
 \end{gathered}
\end{equation}
The second line can be stronger than uniqueness of
ergodic decomposition because of the possible nonergodic
points of $K$.

\begin{thm}\label{th:lift}
If~\eqref{eq:criterion} holds, then every uniformly
logarithmically generic point of law $\nu$ lifts to
every joining over $\nu$ with any subshift $Z$ satisfying
the hypotheses of Theorem~\ref{th:log}. Without any
condition on $\nu$ the conclusion holds for each $y$
that is generic for $\nu$ on prefixes.

When $Y$ is a finite-alphabet full shift,
condition~\eqref{eq:criterion} is necessary for the first
assertion. It is necessary even if $Z$ is always the binary
full shift and the only joinings requested are the laws of
\[
       v\longmapsto (v,\ind_A(v)^{\Z}),\qquad v\sim\nu ,
\]
for invariant Borel sets $A$. The second coordinate in
this display is a constant sequence.
\end{thm}

Every finite mixture of ergodic laws meets the condition.
So too does a positive mixture of Bernoulli laws of
parameters $1/(j+2)$, $j=1,2,\ldots$, with total weight
one. Giving positive weight also to the limiting parameter
zero breaks the first line. Section~\ref{sec:components}
gives a separate obstruction to the second line.

\subsect{Continuity for dominated laws}
Let $\cD_\nu$ consist of invariant probabilities
$\lambda\le C\nu$ for some finite $C$ depending on
$\lambda$. All measure spaces below use the weak topology
unless otherwise specified.

\begin{lem}\label{lem:tv}
Condition~\eqref{eq:criterion} is equivalent to either
of the following assertions about sequences $\lambda_j$
in $\cD_\nu$ converging weakly to $\nu$.
\begin{enumerate}
\item $\lambda_j(A)\to\nu(A)$ for each invariant
Borel set $A$.
\item $\lambda_j\to\nu$ in total variation.
\end{enumerate}
\end{lem}

\begin{proof}
Let $e(v)$ be the limit of the ordinary empirical
laws, with a fixed value on the invariant exceptional
set. By the pointwise ergodic theorem applied to a
countable dense family of tests \cite{Walters}, $e$
is defined almost surely and $e_*\nu=\pi$. To recall
why this gives the ergodic decomposition, first define
$\pi=e_*\nu$. The law of $(e(v),v)$ is
$\pi(d\theta)\theta(dv)$. Indeed for a continuous test
of $v$ multiplied by a bounded Borel function of $e(v)$,
average the first test along the orbit, using invariance
of the second. This proves the identity on product tests.
Hence for $\pi$-almost every $\theta$ the empirical law
equals $\theta$ at $\theta$-almost every point, which
implies ergodicity by integrating over any invariant
set. The same empirical map recovers any decomposition
into ergodic laws, proving uniqueness on that class.

The elements of $\cD_\nu$ are exactly
the barycenters of probabilities $q$ of bounded density
with respect to $\pi$. Indeed a density $f$ on the
components gives density $f\circ e$ on $Y$. Conversely,
an invariant density on $Y$ is constant almost surely
on almost every component. For the corresponding pair,
$e_*\lambda=q$.

Assume the first assertion. Every probability $q$ on $K$
is a weak limit of probabilities $q_j$ of bounded
density with respect to $\pi$. Approximate by finite
atomic laws, then replace each atom by $\pi$ conditioned
on a small ball. If $q$ has barycenter $\nu$, the
barycenters of $q_j$ converge weakly to $\nu$.
Applying the first assertion to inverse images under
$e$ shows that $q_j$ converge setwise to $\pi$. Thus
$q=\pi$.

A nonisolated atom of $\pi$ could be replaced by
its mass times $\pi$ conditioned on successively
smaller punctured balls about it. The resulting laws
would converge weakly to $\pi$ while giving that
singleton mass zero, again contradicting the first
assertion. If $\pi$ has a diffuse part of mass $b>0$,
partition $K$ at step $j$ into finitely many Borel sets
of diameter less than $1/j$. In each set of positive
diffuse mass, move that mass onto a subset of relative
diffuse mass in $(0,2^{-j-2}]$ by normalized restriction.
Avoid all atoms in these subsets and keep the atomic
part fixed. The resulting probabilities have bounded
densities individually and converge weakly to $\pi$.
The union of the chosen subsets over $j\ge1$ has mass
at most $b/2$ under $\pi$ and at least $b$ under each
approximation. Its inverse image under $e$ gives the
contradiction.

Conversely assume~\eqref{eq:criterion} and take any
$\lambda_j\to\nu$ as in the statement. By compactness
of $K$ and continuity of the barycenter every limit
of $e_*\lambda_j$ equals $\pi$. The mass of each
isolated singleton in $K$ therefore converges. Finitely
many such singletons capture arbitrarily close to full
$\pi$-mass, proving total variation convergence on $K$,
and hence also for the barycenters. This proves the
second assertion, which implies the first.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{th:lift}]
Let $b_m$ denote the empirical law of $S^ny$ with the
normalized weights of $\ell_m$. Their variation is
$O(2^{-m})$. If $y$ is generic on prefixes, $b_m\to\nu$
by partial summation on $I_m$ itself, using
$\sup_{t\ge 2^m}|S_f(t)|/t\to0$ for each centered
prefix sum $S_f$. In this case apply Lemma~\ref{lem:fit}
directly with $\xi_J=\xi$.

For general uniform logarithmic genericity we claim that
\begin{equation}\label{eq:dist}
    \frac1b\sum_{m=s}^{s+b-1}d(b_m,\cD_\nu)\to0
                           \quad\text{uniformly in }s.
\end{equation}
Take any weak limit $\Lambda$ of the empirical
distributions of the $b_m$ over intervals of indices
of diverging length. It is supported on invariant
measures by the variation bound. Its barycenter is
$\nu$ by~\eqref{eq:dyadic}. Each member of its support
is in the closure of $\cD_\nu$. Indeed condition
$\Lambda$ on an arbitrarily small ball around that
member. The new barycenter lies in the closed ball
and is dominated by $\nu$ divided by the mass of the
ball. This proves~\eqref{eq:dist} by continuity of
the distance to a set.

Take $\lambda_m\in\cD_\nu$ within $1/(m+1)$ of the
infimal distance to $b_m$. For $\lambda\in\cD_\nu$
write
\[
     \cL(\lambda)(dv,dx)
          =\frac{\dd\lambda}{\dd\nu}(v)\,\xi(dv,dx).
\]
This law is invariant since the density is invariant
almost surely, and its projection is $\lambda$. Over
any intervals of indices of length tending to infinity
the averages of the $\lambda_m$ converge weakly to
$\nu$ by~\eqref{eq:dist}. Hence they converge in total
variation by Lemma~\ref{lem:tv}. By affineness and the
density formula the corresponding averages of
$\cL(\lambda_m)$ converge in total variation to $\xi$.

On $I_m$ take a free word minimizing the distance of
the empirical joint law to $\cL(\lambda_m)$, with
a fixed completion. The distances have uniformly
vanishing averages over long intervals of indices.
Otherwise by~\eqref{eq:dist} there would be a subsequence
with distances bounded below and $d(b_m,\lambda_m)\to0$,
contrary to Lemma~\ref{lem:fit}.

In both cases concatenate the free words. The completions
have negligible effect, so~\eqref{eq:dyadic} gives
uniform logarithmic convergence of the joint laws to
$\xi$. The second marginal is supported on $Z$.
Theorem~\ref{th:log} replaces the name by a point of
$Z$ without changing the limits, since for each fixed
window of coordinates the changed dates form a
logarithmically negligible set.
\end{proof}

\section{How lifting can fail on a full shift}\label{sec:components}

Suppose condition~\eqref{eq:criterion} fails. By
Lemma~\ref{lem:tv}, passing to a subsequence and
complementing an invariant set if needed, there are
invariant $\lambda_k\le C_k\nu$ tending weakly to
$\nu$, an invariant Borel set $A$ and $\delta>0$ with
\begin{equation}\label{eq:jump}
                \lambda_k(A)\ge\nu(A)+\delta
                                  \qquad(k\ge1).
\end{equation}
We build a name using $\lambda_k$ on runs of $k$
successive dyadic intervals. For each fixed $k$ this
type must retain positive weight on a sequence of
prefixes. At the same time the combined base law must
be close to $\nu$ on every long run of intervals.

\subsect{Arranging the laws}
Let $W_0$ be the single letter $0$. Recursively form
\[
            W_k=(W_{k-1})^{N_k}\,k^k ,
\]
where $k^k$ means $k$ copies of letter $k$. Choose
$N_k\ge2$ large enough that $a_k=k/|W_k|$ satisfies
$a_kC_k\le 2^{-k-2}$. Write $(t_m)_{m\ge0}$ for the
limit of these nested words. Along the prefixes $W_j$
the limiting letter frequencies are
\[
    p_0=\prod_{l\ge1}(1-a_l),\qquad
    p_k=a_k\prod_{l>k}(1-a_l)\quad(k\ge1).
\]
They are positive and sum to one by telescoping.
The law
\[
                \lambda_0=\frac{\nu-\sum_{k\ge1}p_k\lambda_k}{p_0}
\]
is an invariant probability by the choice of $a_k$.

The averages of $\lambda_{t_m}$ on the words $W_j$
tend to $\nu$ by the frequency formulas. For fixed $j$
the whole sequence is tiled by copies of $W_j$ and
letters $k>j$. Any interval loses at most $2|W_j|$
sites in cut copies. Taking $j$ large makes both the
average on the complete copies and all the individual
laws with $k>j$ close to $\nu$. This proves uniform
convergence of averages on long intervals of indices.

For a full shift $Y$, write on $I_m$ a word with
logarithmic empirical law within $o(1)$ of
$\lambda_{t_m}$. Lemma~\ref{lem:fit} with a one-point
base gives these words with arbitrary completions.
The resulting $y\in Y$ is uniformly logarithmically
generic for $\nu$ by~\eqref{eq:dyadic}.

\begin{proof}[Proof of necessity in Theorem~\ref{th:lift}]
Suppose a point $x$ lifts $y$ to the indicated graph law
$\xi$ for $A$. Let $\gamma_m$ be the logarithmic
empirical joint law on $I_m$. For each \emph{fixed}
$k\ge1$ consider the subprobabilities
\[
           \frac1{|W_j|}\sum_{\substack{0\le m<|W_j|\\t_m=k}}
                    \gamma_m .
\]
Every limit is dominated by $\xi$ since the unrestricted
averages converge to $\xi$. Its first marginal is
$p_k\lambda_k$, and it is invariant by the vanishing
variation on $I_m$. Domination by a graph law forces
the same graph almost surely. Thus these limits are
unique, and the mean of the response bit on the
selected intervals, normalized now by their number,
tends to $\lambda_k(A)$.

In each $W_j$ the letters $k$ come in whole groups of
$k$ consecutive copies. Hence for each $k$ some such
group has mean response at least $\nu(A)+\delta/2$
by~\eqref{eq:jump}. Let $k\to\infty$. This contradicts
the uniform convergence in~\eqref{eq:dyadic} for the
response bit. The order of choices is important. We
first let $j$ grow for fixed $k$, and only then select
a window of $k$ complete intervals.
\end{proof}

\subsect{Periodic components and an ergodic response}
The following example isolates the uniqueness
requirement in~\eqref{eq:criterion}. Start with $\eta_0$
uniform on the alternating binary orbit. Take
$w_0=9/10$, $w_j=2^{-j}/10$ for $j\ge1$.
Inductively take a new periodic law $\eta_j$ with
ones on one parity in each name, with mean greater
than $2/5$, and at distance less than $1/j$ from
\[
            \left(\sum_{i<j}w_i\eta_i\right)\bigg/
                         \left(\sum_{i<j}w_i\right).
\]
Indeed, align the parities and concatenate long repeats
of even periods in the required proportions. Repeat
the resulting word periodically. The target mean is
at least $9/20$. An even zero string longer than all
previous gaps and negligible compared with the length
of the new word ensures distinctness.

Then $\nu=\sum w_i\eta_i$ has $\eta_j\to\nu$.
All its components are isolated in $K$, while the
point mass at $\nu$ is another probability on $K$
with barycenter $\nu$. Use $\lambda_k=\eta_k$ in the
construction of $y$ above. There is even a graph
joining with an ergodic response marginal which
cannot be lifted over $y$. On each orbit with index
$j\ge1$, assign the alternating sign name equal to
$+1$ on the parity of its ones. On orbit zero give
that parity sign $-1$. The rule is measurable and
equivariant and the response marginal is uniform on
the alternating orbit. The integral of $v_0x_0$ on
the graph over $\eta_j$ is greater than $2/5$ for
$j\ge1$ and its global integral is at most $-2/5$.
The same subprobability argument now applies to
$v_0x_0$. The response was free to be any point of
the full sign shift.

\subsect{A fair Bernoulli response}
Both alphabets can be binary and the response marginal
can even be the fair Bernoulli law. Let $\tau$ be
normalized Lebesgue measure on $[1/2,9/16]$. Choose
probabilities $\tau_k\to\tau$ weakly, with bounded
densities individually, all concentrated on one Borel
set $E$ of $\tau$-mass at most $1/8$. For example,
divide the interval into $k$ equal pieces and put the
mass of each piece uniformly on its leftmost fraction
$2^{-k-4}$. Take the union of these small intervals
over all $k$ for $E$.

Write $B_t$ here for the Bernoulli law of parameter $t$.
Take $\nu=\int B_t\dd\tau(t)$ and
$\lambda_k=\int B_t\dd\tau_k(t)$ in the construction above.
The required convergence follows from continuity of
$t\mapsto B_t$. Conditional on $t$, make the pairs
of bits independent across sites. At each site use
a uniform variable $U$ in $[0,1]$. Set the first bit
to $\ind_{\{U<t\}}$ and the second to $\ind_{\{U<1/2\}}$
if $t\in E$, complementing the latter if $t\notin E$.
The probability of agreement is at least $15/16$ on
$E$ and at most $1/16$ off $E$. Its global value is
less than $1/4$.

This joining is not a graph, but domination still
suffices. Under the joining the first-coordinate
frequency recovers $t$ and the frequency of agreement
recovers the conditional probability of agreement,
almost surely. In a dominated subprobability with
first marginal $p_k\lambda_k$ the recovered parameter
lies in $E$ almost surely. By invariance the integral
of agreement after normalization is therefore at least
$15/16$. Applying the argument with groups of $k$
intervals to agreement contradicts uniform convergence.
Thus ergodicity of the prescribed response alone cannot
replace the assumption on the base in
Theorem~\ref{th:lift}.

\par
\subsect{Arithmetic input and assistance}
The ordinary Chowla theorem in Section~\ref{sec:arithmetic}
is due to Vojdanovski with Codex \cite{V}. His paper uses
the Dirichlet case of \cite[Corollary~1.2]{OAI}. For the
affine Liouville input we also obtained a Lean~4.35.0
check with the compact GRH formalization from Alp\"oge's
work with Claude \cite{Alpoge}, as described in
\cite[closing note]{Pouly}. The accompanying file
\texttt{Packing.lean} on Zenodo checks Lemma~\ref{lem:packing},
the gap estimate~\eqref{eq:long} and the individual
count bound in Proposition~\ref{prop:upper} under its
support hypotheses. These checks use Lean~4.35.0 and
Mathlib. The complete dynamical and arithmetic arguments
in this paper have not been formally verified. OpenAI Codex (GPT-6)
provided substantial assistance with the research,
proofs, literature searches, writing, internal review
and preparation of the files. No part is claimed to
have been verified and understood by a human.

\end{document}